\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Affine interpolation in thin slabs and a test for real measurement arrays},pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\smin}{\sigma_{\min}}
\newcommand{\ind}{\mathbf 1}

\newcommand{\BL}{\mathrm{BL}}
\allowdisplaybreaks[2]
\title[Affine interpolation in thin slabs]{Affine interpolation in thin slabs and a test\\ for real measurement arrays}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}
\subjclass[2020]{Primary 52C10, 15A18. Secondary 42C15, 41A05}
\keywords{Interpolation, small simplices, factorial moments, least singular value, real phase retrieval}
\begin{document}
\begin{abstract}
Consider bounded scalar data at $N$ sites in four dimensions. We give
conditions under which, if every five sites are affinely independent,
the largest coefficient norm of a five-site affine interpolant grows
faster than $N$. The hypotheses concern
the limiting distribution of the data and reciprocal volumes of
quadruples. A quantitative version gives a power gain. We apply the
result to real arrays of $2m-1$ measurements in dimension $m$ by
projecting off $m-5$ rows and retaining one coefficient from the
discarded directions. This gives $o(m^{-2})$ for the worst square
restriction under an explicit condition on the projections. The proof
counts quadruples near a moving hyperplane. A fourth moment bounds
the probability of an empty region, and a separate determinant
estimate controls multiplicity on that event.
\end{abstract}
\maketitle

\section{Interpolation and measurements}

For each $N$ let $p_i\in\R^4$ be sites with marks $z_i\in\R$,
$1\le i\le N$. Assume all pairs $(p_i,z_i)$ lie in a fixed compact set.
Use column vectors $u_i=(1,p_i)$ and write $\mu_N$ for the empirical
probability measure on the pairs. Put
\[
 V(i_1,\ldots,i_j)=\norm{u_{i_1}\wedge\cdots\wedge u_{i_j}},
 \qquad 1\le j\le4.
\]
This is the square root of the Gram determinant. In a sum marked
with a star the indices are ordered and distinct. Our volume
hypothesis is
\begin{equation}\label{eq:ui}
  \lim_{\delta\downarrow0}\limsup_{N\to\infty}
      N^{-4}\sum_{i_1,\ldots,i_4}^{*}
       \frac{\ind_{\{V<\delta\}}}{V}=0 ,
\end{equation}
with infinite summand for $V=0$. Define $L_N$ to be the least finite
$L\ge0$ such that
\begin{equation}\label{eq:interp}
  \left|\sum_i c_i z_i\right|\le L\left\|\sum_i c_i u_i\right\|
    \qquad\text{if }c\in\R^N,\quad |\supp c|\le5 .
\end{equation}
Set $L_N=+\infty$ if no finite bound works.
If every five $u_i$ are independent, $L_N$ is the largest Euclidean
norm of an affine coefficient vector interpolating any five marks.

\begin{theorem}\label{th:main}
Suppose \eqref{eq:ui} holds and $\mu_N$ converges weakly to $\mu$.
Take the absolutely continuous part of the positional marginal on
$\R^4$ and retain the conditional mark law there. If the resulting
measure is not supported on the graph of an affine function, then
\[
                         L_N/N\longrightarrow\infty .
\]
\end{theorem}

For a bounded Lipschitz function $g$ write
$\norm{g}_{\BL}=\norm{g}_\infty+\operatorname{Lip}(g)$.
We use the distance between measures obtained by testing against the
unit ball of this norm.

\begin{theorem}\label{th:power}
Assume that the positional marginal of $\mu$ has a Lipschitz density
on $\R^4$ and the nonaffinity condition of Theorem~\ref{th:main}
holds. If $0<\alpha,\gamma\le1$ and
\begin{equation}\label{eq:rates}
       N^{-4}\sum_{i_1,\ldots,i_4}^{*} V^{-1-\alpha}=O(1),
       \qquad d_{\BL}(\mu_N,\mu)=O(N^{-\gamma}),
\end{equation}
then, for $c=\alpha\gamma/1000$, one has $L_N>N^{1+c}$ for all
sufficiently large $N$.
\end{theorem}

The powers are chosen for convenience. The condition on four sites
does not prescribe a minimum volume for five. Theorems
\ref{th:main} and \ref{th:power} concern deterministic arrays. The
probability spaces in the proof are for counting incidences.

\subsection*{Measurement arrays}
Let $A$ have $2m-1$ real rows $a_i\T$ in dimension $m$, each of norm
at most one. Suppose every $m$ rows are independent and put
\[
                   \omega(A)=\min_{|B|=m}\smin(A_B).
\]
Here $\smin$ is the least singular value. Choose $m-5$ rows indexed by
$H$ and identify their orthogonal complement isometrically with
$\R^5$ by $U:\R^5\to\R^m$ onto that complement. Take $N\asymp m$
other rows with nonzero first projected coordinate $r_i$. Write
\begin{equation}\label{eq:data}
      a_i/r_i=Uu_i+A_H\T f_i,\quad
      u_i=(1,p_i),\qquad z_i=m^{-1}\langle v,f_i\rangle ,
\end{equation}
where $v\in\R^H$ is any one unit vector common to the $N$ rows.
All choices may vary with $m$. When the resulting sites and marks are
uniformly bounded, the following conclusion applies.

\begin{corollary}\label{co:frame}
If the data in \eqref{eq:data} satisfy Theorem~\ref{th:main}, then
$\omega(A)=o(m^{-2})$. Under the hypotheses of Theorem~\ref{th:power}
one has $\omega(A)=O(m^{-2-c})$ with the same $c$.
\end{corollary}
\begin{proof}
For $c_i$ supported on five of the remaining indices,
$U\sum c_i u_i$ has coefficients $c_i/r_i$ on those rows and
$-\sum c_i f_i$ on $H$. Their combined norm is at most
$\omega(A)^{-1}\norm{\sum c_i u_i}$. Hence $L_N\le1/(m\omega(A))$.
\end{proof}

For Euclidean distance modulo sign this score equals the optimal
lower Lipschitz constant of $x\mapsto |Ax|$. Indeed the squared
measurement distance is the minimum over $S$ of
$\norm{A_S(x-y)}^2+\norm{A_{S^c}(x+y)}^2$. One term uses at least
$m$ rows. To see sharpness choose $x-y$ a unit least singular vector
on a minimizing block and $x+y$ a unit vector in the kernel of its
complement.

The estimate $\omega(A)=O(m^{-2})$ without a distributional condition
is proved by angular projection in \cite{IS}. Balan and Wang
\cite[Conjecture 5.1]{BW} ask for a universal exponential upper bound.
Our test requires a suitable choice in \eqref{eq:data}. We do not
know that such choices must exist. The result also differs in scope
from exponential estimates for random arrays, including
\cite{Ha,WHY}.

\subsection*{Idea of the proof}
The use of moving projections is inspired by the crossing argument
in the manuscript communicated by Speciel \cite{Sp} on the planar
Motzkin--Schmidt problem. We use no conclusion from that manuscript.
See also Bhowmick and Gottwald \cite{BG} for the planar strip problem.
Here four freely varying parameters give four factorial moments. A
nearly coplanar quadruple in three of the coordinates, carrying marks
that cannot be fitted on that plane, forces a distant box to miss a
wide slab in the fourth coordinate. We will need the order of the
probability of this event and a bound for the number of quadruples
it can support. The latter issue persists even when the limiting
density is smooth.

\section{Counts at the inverse population scale}\label{sec:counts}

For the qualitative assertion we may assume a bounded positional
density. Indeed, restrict the absolutely continuous part to where its
density is at most $B$. For some finite $B$ this retains nonaffinity.
Otherwise the fitting functions for all sufficiently large $B$ agree,
by uniqueness on any set of positive four-dimensional measure. The
restricted measure after normalization can be realized as a weak
limit of subarrays of size asymptotic to its mass times $N$. To see
this, partition a box containing the data into small continuity boxes
for $\mu$. In each keep the smaller of the available count and the
integer part of $N$ times the desired unnormalized mass. First keep
the partition fixed and then let its mesh go to zero sufficiently
slowly. Condition \eqref{eq:ui} passes to these subarrays, and the
score in \eqref{eq:interp} can only decrease upon restriction.

Write $p=(x,y)\in\R^3\times\R$ and $h(x)=(1,x)\in\R^4$.
We use bounded positional density $g$ and the disintegration
\[
        \dd\mu(p,z)=g(x,y)\dd x\dd y\,\nu_{x,y}(\dd z).
\]
For a parameter $\theta=(b,a)\in\R\times\R^3$ form the offsets
and the measure on a section
\begin{equation}\label{eq:offsets}
 w_i=N(y_i-\theta\cdot h(x_i)),\qquad
 \dd\lambda_\theta(x,z)=g(x,\theta\cdot h(x))\dd x\,
                  \nu_{x,\theta\cdot h(x)}(\dd z).
\end{equation}
We use Borel versions, with changes on null sets immaterial after
integration in $\theta$. The masses of these measures are uniformly
bounded. All parameter tests have support in a common compact box.
Below, $C$ denotes a constant independent of $N$ and of the varying
slab widths and determinant thresholds.

\begin{lemma}\label{le:counts}
Let $1\le j\le4$ and let $F$ be bounded Lipschitz in $\theta$ and
$j$ pairs $(x,z)$, with compact parameter support. Then
\begin{align}
 &(2t)^{-j}\int\sum_{i_1,\ldots,i_j}^{*}
 F\big(\theta,(x_{i_l},z_{i_l})_{l=1}^j\big)
               \prod_{l=1}^j\ind_{\{|w_{i_l}|\le t\}}\dd\theta
 \nonumber\\
 &\hspace{28mm}=\int\!\int F\,\dd\lambda_\theta^{\otimes j}
                       \dd\theta+\mathcal E .\label{eq:mom}
\end{align}
Under \eqref{eq:ui}, $\mathcal E\to0$ for fixed $t>0$ and fixed
$F$. Under \eqref{eq:rates}, uniformly for $0<t\le\sqrt N$,
\begin{equation}\label{eq:mompower}
         |\mathcal E|\le C\norm F_{\BL}N^{-\xi},\qquad
                      \xi=\alpha\gamma/40 .
\end{equation}
\end{lemma}

\begin{proof}
For all $j<4$ the volume assumptions follow by extending to four
indices, since adjoining one row increases volume by at most a
bounded factor. The ordered distinct tuple measures, normalized by
$N^j$, converge weakly to $\mu^{\otimes j}$ by deleting the repeated
indices in product measures. The limiting inverse-volume tails in
\eqref{eq:ui} also vanish. Indeed the nonnegative function
$\ind_{\{V<\delta\}}/V$ is lower semicontinuous, as is $V^{-1-\alpha}$
in the power case.

Set $s=t/N$. For a tuple let $D$ have rows $h(x_l)\T$, $y=(y_l)_l$
and let $V$ be the row volume of $[D\ \ y]$. Consider the normalized
kernel
\[
 K_s=(2s)^{-j}\int_{\norm{D\theta-y}_\infty\le s}
                   F(\theta,(x_l,z_l)_l)\dd\theta .
\]
On the data box,
\begin{equation}\label{eq:kernel}
              |K_s|\le C\norm F_\infty/V .
\end{equation}
Indeed append a variable $1\le t'\le2$ and use
$(\theta,t')\mapsto t'(\theta,-1)$, with Jacobian bounded below.
The resulting bounded set is mapped by $[D\ \ y]$ into the cube of
radius $2s$. Integration in the $j$ row directions gives the bound.
In particular the bound applies even when $D$ alone is singular.

Choose a Lipschitz cutoff $\chi$ equal to zero for $V\le\delta$,
one for $V\ge2\delta$, and linear in between, with $0<\delta<1$.
For $s\le c_0\delta$ with $c_0$ small enough, one has
\begin{equation}\label{eq:cutoff}
 \norm{\chi K_s}_{\BL}\le C\delta^{-16}\norm F_{\BL},
 \qquad
 \norm{\chi K_s-\chi K_0}_\infty
       \le C s\delta^{-16}\norm F_{\BL}.
\end{equation}
Here $K_0$ is the limit on positive volume. To justify the bounds,
if $V>\delta$ and the slab meets the parameter support, then
$\smin([D\ \ y])\ge c_1\delta$ by the other singular value bounds.
As $y=D\theta+O(s)$ there, testing on the left singular vector of
$D$ gives $\smin(D)\ge c_2\delta$. Some $j$-column minor of $D$
therefore has magnitude at least $c_3\delta^4$ by Cauchy--Binet.

On a chart where such a minor $D_I$ has determinant of magnitude
at least $c_3\delta^4/2$, integrate in $\theta_{I^c}$ over a fixed
box and average over $w\in[-1,1]^j$, substituting
\[
 \theta_I=D_I^{-1}(y-D_{I^c}\theta_{I^c}+s w)
\]
and dividing by $|\det D_I|$. This gives the limit by setting $s=0$.
The inverse and reciprocal determinant have sizes $O(\delta^{-4})$
and Lipschitz bounds $O(\delta^{-8})$ there. For a global formula
weight these charts by the positive parts of
$|\det D_I|-c_3\delta^4/2$, dividing by the larger of their sum and
$c_3\delta^4/2$. The weights sum to one wherever needed and have
Lipschitz bounds $O(\delta^{-4})$. Products with a vanishing weight
extend by zero. These estimates, including the cutoff in $V$, imply
\eqref{eq:cutoff}.

The left side of \eqref{eq:mom} integrates $K_s$ over the distinct
tuple measure. After cutoff we may use the product measure, since
repeated indices have zero volume. With fixed $\delta$, pass to the
limit using \eqref{eq:cutoff}, then remove the cutoff by
\eqref{eq:kernel}. To identify the integral of $K_0$ against
$\mu^{\otimes j}$, integrate $K_s$ against this same law and let
$s\downarrow0$. For a continuous test of each mark, differentiation
in $y$ at $y=\theta\cdot h(x)$ holds for almost every $(x,\theta)$,
by Fubini in $b$. The averages are bounded by the density bound
times the supremum of the test. Uniform approximation by finite
sums of products gives precisely the section integral in
\eqref{eq:mom}.

Under \eqref{eq:rates}, the error is at most
\[
 C\norm F_{\BL}\big(\delta^\alpha+
            \delta^{-16}(N^{-\gamma}+s)\big)
\]
by the tail bound and telescoping the difference of product laws.
Take $\delta=N^{-\gamma/40}$. This proves \eqref{eq:mompower}.
\end{proof}

We record the empty slab consequence. Let $0\le\phi\le1$ be Lipschitz
with support in a velocity box $J\subset\R^3$. By velocity we mean
the coordinate $x$. Put
\[
      d(\theta)=\int\phi(x)\dd\lambda_\theta,\qquad
      X_T(\theta)=\sum_i\phi(x_i)\ind_{\{|w_i|\le T\}}.
\]
Fix a compact parameter box $B$. For the qualitative case let
$\mathcal E_T$ be the set of parameters in $B$ with $X_T=0$ and
$d(\theta)\ge d_0>0$. Then, for every fixed $T\ge1$,
\begin{equation}\label{eq:empty}
            \limsup_{N\to\infty}|\mathcal E_T|\le C T^{-2}.
\end{equation}
For the moment calculation with a possibly discontinuous $d$,
choose a bounded nonnegative Lipschitz $\widetilde d$ approximating
$d$ in $L^4$ on a slightly larger box. Integrate
$(X_T-2T\widetilde d)^4$ against a fixed Lipschitz weight that equals
one on $B$ and vanishes outside the larger box. Lemma~\ref{le:counts}
gives the limiting fourth moment by grouping equal indices. With
exact centering $2Td$, the integrand in the limiting formula is
\[
       2T\int\phi^4\dd\lambda_\theta+
           3\left(2T\int\phi^2\dd\lambda_\theta\right)^2.
\]
Indeed in the centered expansion the terms with singleton blocks
cancel, leaving a single block of four or two pairs. The $L^4$
triangle inequality permits replacing $\widetilde d$ by $d$ in the
limit, for fixed $T$. The displayed expression is $O(T^2)$.
On the indicated empty set the fourth power is at least
$(2Td_0)^4$, giving \eqref{eq:empty}. When $g$ is Lipschitz, $d$
is Lipschitz as well. With \eqref{eq:rates}, the same expansion has
error $O(T^4 N^{-\xi})$, so for $1\le T\le\sqrt N$,
\begin{equation}\label{eq:emptyquant}
           |\mathcal E_T|\le C(T^{-2}+N^{-\xi}).
\end{equation}

\section{Where the marked configurations occur}

We give details to allow arbitrary conditional mark laws. In this
section the limiting positional density is bounded, has bounded
support and gives mass one. Write $p=(v,s,y)$ with $v\in\R^2$ and
$x=(v,s)$.

\begin{lemma}\label{le:aff}
If $\mu$ is not supported on an affine graph, there is a positive
measure set of pairs of affine functions $A,B:\R^2\to\R$ such that,
on the plane $s=A(v),\ y=B(v)$, the measure
\[
       g(v,A(v),B(v))\dd v\,\nu_{v,A(v),B(v)}(\dd z)
\]
is not supported on a graph affine in $v$. The parameters of $A,B$
have ordinary Lebesgue measure.
\end{lemma}

\begin{proof}
Suppose the plane measures are almost always supported on affine
graphs. Integrating over the intercepts shows the conditional mark
law is a point mass for almost every position of positive density.
Denote its value by $f$ on $E=\{g>0\}$. Almost every line inherits
affinity on its intersection with $E$, up to one-dimensional null
sets. Indeed take in the $v$ coordinates lines
$v=(t,a+bt)$ and apply Fubini on almost every plane. For fixed
$a,b$ and fixed coefficients of $v_2$ in $A,B$, the intercepts
and $v_1$ coefficients of $A,B$ give all four free parameters of
the remaining line coordinates by a translation. Consequently the
line assertion holds in the chart of directions with nonzero first
coordinate.

In particular
\begin{equation}\label{eq:mid}
              f(x)+f(y)=2f((x+y)/2)
\end{equation}
for almost every pair in $\R^4$ with all three points in $E$.
This follows by taking two line parameters and their midpoint on
almost every line. The change of variables from a line and its two
parameters to the two points is smooth and invertible when their
first coordinates differ.

For clarity we give the local argument on a measurable domain.
Choose a ball of radius $R$ centered at a density point of $E$,
with missing fraction less than $10^{-7}$. Write $B_j$ for the
concentric ball of radius $R/j$. For almost every $h\in B(0,R/8)$,
$f(x+h)-f(x)$ has a common value $D(h)$ at almost all
$x\in B_2$ with $x,x+h\in E$. To compare two such points $x,y$,
choose $z\in B_2$ with
\[
 z,z+h,(z+x+h)/2,(z+y+h)/2\in E.
\]
These requirements exclude at most $(2+2\cdot 2^4)$ times the
missing volume of the original ball. Applying \eqref{eq:mid}
to the pairs $(x+h,z),(x,z+h)$ and similarly for $y$ proves the
claim by Fubini.

The average of this difference over the allowed $x$ defines a
continuous version of $D$ by continuity of translations in $L^1$,
using the boundedness of $f$ and a denominator bounded away from
zero. For almost every $h,k$ of lengths less than $R/32$ choose
$x\in B_4$ with $x,x+h,x+h+k\in E$. Again there is positive volume
of choices, so telescoping gives $D(h+k)=D(h)+D(k)$. Continuity
extends the identity to all such $h,k$, whence $D$ is linear near
zero by rational subdivision and continuity. Thus $f$ agrees almost
everywhere on $E$ in a sufficiently small concentric ball with an
affine function. Indeed subtract its linear part and compare almost
every pair in that ball. The intersection with $E$ has positive
measure. For almost every $y\in E$ the line through $y$ and almost
every point of this intersection has a positive length of agreement
and satisfies the line assertion also at $y$. This last statement
follows in the same line coordinates by Fubini. The two affine
functions on the line agree at $y$. This proves global affinity,
a contradiction.
\end{proof}

For four sampled pairs $(x_l,z_l)$ let $D$ have rows $h(x_l)\T$,
write $z=(z_l)_{l=1}^4$, and let $P$ be the plane through the first
three velocities whenever they are noncollinear.

\begin{lemma}\label{le:rich}
Suppose $\mu$ is not supported on an affine graph. There are a compact parameter box, a number $d_0>0$, a velocity
box $J$ and a Lipschitz $\phi$ as in Section~\ref{sec:counts}, and
tests $0\le F_r\le1$ of Lipschitz norm $O(r^{-1})$ for all small
$r>0$, with the following properties. Their parameter support is in
the fixed box. On their positive sets
\begin{equation}\label{eq:rich}
 \begin{gathered}
  \text{the triangle on }x_1,x_2,x_3\text{ has area at least }d_0,
       \qquad |\det D|\le C r ,\\
       \smin([D\ \ z])\ge d_0,\qquad
                  \operatorname{dist}(P,J)\ge d_0 .
 \end{gathered}
\end{equation}
Moreover for a fixed $c_1>0$,
\begin{equation}\label{eq:mass}
 \int_{\{d(\theta)\ge 2d_0\}}\int F_r\,
          \dd\lambda_\theta^{\otimes4}\dd\theta\ \ge\ c_1 r .
\end{equation}
\end{lemma}

\begin{proof}
On the planes from Lemma~\ref{le:aff}, four samples of positive
product measure have independent rows $(1,v_l,z_l)$. Indeed the
essential span is full, and the first three $v_l$ are noncollinear
almost surely by absolute continuity. In the plane parameters use
a free number $a_3$ in a bounded interval and write
\[
       B(v)=b+a_1v_1+a_2v_2+a_3 A(v).
\]
For fixed $A,a_3$ this is an invertible change of the three
parameters of $B$ to $(b,a_1,a_2)$. Thus we have a positive measure
set of $(\theta,A)$ and four samples at
$x_l=(v_l,A(v_l))$, with positive densities in the sections. Here
$P$ is the graph of $A$, and $[D\ \ z]$ has full row rank.
For almost every such choice the full section $\lambda_\theta$ has
positive mass away from $P$. In fact the positional density on the
section is positive on a set of positive three-dimensional measure
for almost every contributing $\theta$, by Fubini in the intercept
of $A$. A plane has zero three-dimensional measure.

Choose a single box $J$ away from $P$ and a nonnegative Lipschitz
bump $\phi$ in it with $d(\theta)>0$, retaining positive measure.
This is possible by a countable choice of boxes and bumps. Similarly
choose compact parameter bounds and strict positive margins for
all conditions in \eqref{eq:rich} other than the determinant, and
for $d(\theta)\ge2d_0$, first decreasing $d_0$ as necessary. By a
further countable restriction we may choose a fixed Lipschitz test
$F$ supported where the geometric margins hold and equal to one on
a smaller such set of positive measure. These choices can be made
using open boxes in the sample and parameter variables since the
geometric conditions with strict margins are open.

For fixed $v_1,v_2,v_3$ change the three parameters of $A$ into
$s_l=A(v_l)$, $l=1,2,3$. The Jacobian is nonzero for noncollinear
$v_l$. Keep $v_4$ fixed and vary $s_4$ in
$[A(v_4),A(v_4)+r]$. For almost every choice above, the average over
this interval of
\[
  g(x_4,\theta\cdot h(x_4))
  \int F\big(\theta,(x_l,z_l)_{l=1}^4\big)
                 \nu_{x_4,\theta\cdot h(x_4)}(\dd z_4)
\]
converges to its value at the left endpoint. To justify this, use
one-dimensional differentiation for a countable dense family of
continuous tests in $z_4$ first. The exceptional values of $s_4$
are null for almost every $(\theta,v_4)$, and the intercept of
$A$ varies with Lebesgue measure. Uniform approximation and
continuity in $s_4$ give the assertion for the displayed integrand,
including its other fixed arguments.
Over the interval $|\det D|\le C r$ by multilinearity. Multiply
$F$ by a Lipschitz cutoff in $|\det D|/r$ equal to one up to this
constant and zero beyond twice the constant. This gives $F_r$.
Fatou's lemma applied to the interval averages after the change of
variables yields \eqref{eq:mass}.
\end{proof}

\section{Exclusion and multiplicity}

Assume first along a subsequence that $L_N\le RN$ for a fixed
$R\ge1$. We will use the same estimates later with varying $R$.
Let $t=c_2/R$ for a small fixed $c_2>0$ and put
\[
          G(\theta)=\sum_{i_1,\ldots,i_4}^{*}
              F_r(\theta,(x_{i_l},z_{i_l})_{l=1}^4)
                    \prod_{l=1}^4\ind_{\{|w_{i_l}|\le t\}}.
\]

\begin{lemma}\label{le:hole}
If $G(\theta)>0$, and $P$ is obtained from any contributing
quadruple, then every index $i$ satisfies
\[
             \operatorname{dist}(x_i,P)\le C r(1+R |w_i|).
\]
In particular all $K$ sites with $|w_i|\le t$ have velocities in
the same $Cr$-neighborhood of a plane, and $X_T=0$ for
$T=c_3/(Rr)$ with a sufficiently small fixed $c_3>0$ and small $r$.
\end{lemma}
\begin{proof}
Use the rows of the contributing quadruple, numbered locally from
one to four. The matrix $D$ must be invertible. Otherwise for a
unit vector $\beta$ with $D\T\beta=0$,
\eqref{eq:rich} gives $|\langle z,\beta\rangle|\ge d_0$, whereas
\eqref{eq:interp} gives at most $2Rt$. Choose $2c_2<d_0/2$.
For each $i$ solve $D\T\beta=h(x_i)$. Applying \eqref{eq:interp}
to this combination minus row $i$ gives
\[
        |\langle z,\beta\rangle-z_i|
                  \le R(|w_i|+2t\norm{\beta}).
\]
All coordinates other than the last one of the combined $u$'s
vanish. By \eqref{eq:rich},
$d_0\norm{\beta}\le\norm{h(x_i)}+|\langle z,\beta\rangle|$.
Absorption gives $\norm{\beta}\le C(1+R |w_i|)$.
The fourth velocity has distance at most $Cr$ from $P$, by the
first two bounds in \eqref{eq:rich}. Affine combination proves the
claim, including the exclusion by the distance from $P$ to $J$.
\end{proof}

We need more than the probability bound on $X_T=0$, since $G$ can
count many quadruples at the same parameter. Let $0<r<\eta<1$.
On $G>0$ the $K$ velocities in Lemma~\ref{le:hole} can be divided
into at most $M=C\eta^{-2}$ groups of diameter at most $C\eta$ by
covering their projections onto $P$. Four from a common group
satisfy
\begin{equation}\label{eq:small}
  \operatorname{diam}\{x_l:1\le l\le4\}\le C\eta,\qquad
                     |\det D|\le C r\eta^2.
\end{equation}
Indeed the last difference coordinate normal to the plane is
$O(r)$. Use fixed sufficiently large constants in these conditions.
Write $B_r(\theta)$ for the count of all ordered distinct quadruples
in the $t$ window satisfying \eqref{eq:small}, regardless of $G$.
For all parameters one has
\begin{equation}\label{eq:multi}
      G\le C M^3 B_r+C M^4\ind_{\{G>0\}} .
\end{equation}
For $G>0$ use $G\le K^4$, H\"older on the group sizes and the
inequality $k^4\le C(k(k-1)(k-2)(k-3)+1)$ for integers $k\ge0$.

On any fixed parameter box $\mathcal B$,
\begin{equation}\label{eq:bad}
     \limsup_{N\to\infty}\int_{\mathcal B} B_r\dd\theta
                     \le C t^4 r\eta^8
\end{equation}
for fixed $t,r,\eta$. Under \eqref{eq:rates} and $t\le\sqrt N$,
the integral itself satisfies the same upper bound with the
additional term $C_\eta t^4 N^{-\xi}/r$. To prove these assertions
use a Lipschitz majorant of the indicators in \eqref{eq:small} with
support in the doubled bounds and norm $O_\eta(1/r)$, and a fixed
parameter cutoff. In the section integral in Lemma~\ref{le:counts},
the density bound reduces the problem to volume in four velocities.
After fixing the first one, subtract it from the other three and
divide the differences by $\eta$, contributing $\eta^9$. Three
vectors in a bounded ball of $\R^3$ have determinant at most
$Cr/\eta$ in absolute value on a set of volume $O(r/\eta)$.
Indeed for fixed first two vectors the third lies in a slab of
width bounded by $Cr/\eta$ divided by their parallelogram area.
The reciprocal area is integrable, by radial integration and the
angular factor $\sin\theta$ in three dimensions. This proves
\eqref{eq:bad} and the stated error estimate.

\begin{proof}[Proof of Theorems~\ref{th:main} and \ref{th:power}]
Use a parameter box $\mathcal B$ containing the support of $F_r$.
First suppose $g$ is Lipschitz. Choose a fixed Lipschitz weight
$0\le W\le1$ equal to one where $d\ge2d_0$ in this box, zero where
$d\le d_0$. We only use it there. Lemmas~\ref{le:counts} and
\ref{le:rich} give
\begin{equation}\label{eq:lower}
        \liminf_{N\to\infty}\int W G\dd\theta\ge c_4 t^4 r
\end{equation}
for fixed $t,r$. By \eqref{eq:multi}, \eqref{eq:bad},
Lemma~\ref{le:hole} and \eqref{eq:empty}, if $T=c_3/(Rr)\ge1$,
\begin{equation}\label{eq:balance}
          c_4 t^4 r\le C t^4 r\eta^2+C\eta^{-8}(Rr)^2.
\end{equation}
First choose $\eta$ small, then $r$ small with $R$ fixed.
This is impossible.

For bounded measurable $g$, take a Lipschitz approximation to the
same weight in $L^1(\mathcal B)$ with values in $[0,1]$. In the
limiting section integral in \eqref{eq:lower} the error is at most
$C t^4$ times the $L^1$ distance by the uniform mass bound.
For the empty-set term in \eqref{eq:multi}, the integral of the
approximating weight on $\{G>0\}$ is at most the measure in
\eqref{eq:empty} plus the $L^1$ distance. After taking limits for
fixed $r,t,\eta$, let the approximation error go to zero. This
again gives \eqref{eq:balance}.

Finally, under \eqref{eq:rates} suppose $R=N^c$ suffices along
a subsequence, with $c=\xi/25$. Put $r=N^{-7c}$ and keep $\eta$
small and fixed. Now $T=c_3 N^{6c}$ lies between one and $\sqrt N$
eventually. The test $WF_r$ has norm $O(1/r)$, so
\eqref{eq:mompower}, \eqref{eq:emptyquant} and the quantitative
form of \eqref{eq:bad} give \eqref{eq:balance} with an additional
right side
\[
                C_\eta\big(t^4 N^{-\xi}/r+N^{-\xi}\big).
\]
Both terms are $o(t^4r)$, and $(Rr)^2=N^{-12c}$ while $t^4r$
is a constant times $N^{-11c}$. This gives the contradiction.
\end{proof}

\section{Examples and scope}\label{sec:examples}

We give two checks on the hypotheses. First, any compactly supported
probability law with Lipschitz positional density admits deterministic
samples satisfying \eqref{eq:rates} with $\alpha=1/2$ and
$\gamma=1/7$. For independent samples the expected inverse-volume
moment is bounded. Indeed expose the sites successively. The volume
is at least the product of distances of the second, third and fourth
sites to the affine spans of their predecessors in $\R^4$. This
follows by subtracting the first row and keeping the exterior
coordinates involving the initial constant coordinate. In a bounded
box the negative $3/2$ moment of each distance is uniformly finite
since the codimension is at least two. Conditioning proves the
claim. For the distance of empirical measures partition the bounded
five-dimensional data box into $O(N^{5/7})$ boxes of side at most
$N^{-1/7}$. The expected sum of absolute mass errors is
$O(N^{-1/7})$ by Cauchy--Schwarz and the binomial variances.
The approximation error of a unit Lipschitz function within the
boxes is of the same order. Markov's inequality yields simultaneous
bounds for at least one sample at every $N$.

To realize such data in \eqref{eq:data}, take a joint law with a
smooth density positive on a ball, and retain samples for which all
five-row determinants of the $u_i$ and all six-row determinants of
$(u_i,z_i)$ are nonzero. The extra conditions hold almost surely
by absolute continuity. For $m\ge6$ take $N=m+4$ and split the
ambient coordinates into blocks of lengths $m-5$ and five. In the
first block use $m-5$ coordinate rows as $H$, scaling the first to
length $1/m$. For the other rows use
\[
                a_i=r_i(z_i,b_i,u_i),\qquad b_i\in\R^{m-6},
\]
with $r_i>0$ chosen to give unit length. Take $v$ to select the
first row of $H$. The resulting data are exactly the prescribed
ones. The $b_i$ can be chosen for full spark. Indeed after removing
the coordinate rows of any square test, the five columns of the
$u_i$ and, if still present, the column of the $z_i$ are independent.
Free columns can complete them, so finitely many proper determinant
zero sets are to be avoided.

Second, for an unmarked sequence of sites satisfying \eqref{eq:rates}
with Lipschitz limiting density, one can use the particular marks
$z_i=\norm{p_i}^2$. The bounded Lipschitz estimate passes to this
graph on compact sets and nonaffinity holds on every open ball.
Consequently, among the matrices with five rows $(1,p_i)\T$ there
is one with least singular value $O(N^{-1-c})$. Indeed a bound $b>0$
on all their least singular values from below would give
$L_N\le\sqrt{5}\max_i|z_i|/b$. Equivalently some five sites lie
in a slab of width $O(N^{-1-c})$. For this implication take a unit
right singular vector. The four coefficients of its linear part
have norm bounded below when the five evaluations are small, since
the sites stay bounded. Conversely, a slab containing five sites
gives such a singular value upper bound by subtracting its central
hyperplane.

Finally, \eqref{eq:ui} excludes concentration on almost dependent
quadruples that is invisible to weak convergence. Even with bounded
sites and a smooth limiting density one can move just four sites
within distance $N^{-10}$ of one another, retaining weak convergence
and making \eqref{eq:ui} fail. At the measurement threshold it
remains to control such concentrations and configurations with
singular limiting projections or asymptotically affine marks. Even
an unconditional power improvement of the order proved here would
leave the exponential question open.

\end{document}